\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=25mm,vmargin=24mm]{geometry}
\usepackage{enumitem}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newcommand{\namedref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\hypersetup{pdftitle={Entropy on curves and Mahler measure},pdfauthor={Axel Hu (sponsor), OpenAI Codex (research, writing and formalization)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\T}{\mathbb T}

\newcommand{\cD}{\mathcal D}

\newcommand{\cS}{\mathcal S}
\newcommand{\eps}{\varepsilon}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\mathop{}\!d}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\vol}{\operatorname{covol}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\HH}{\mathsf H}
\newcommand{\hts}{\operatorname{ht}}
\newcommand{\Mah}{\mathcal M}
\newcommand{\KL}{D_{\rm KL}}

\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{\vspace{-8mm}Entropy on curves and Mahler measure}
\author{\normalsize Sponsored by \textbf{Axel Hu}\\[2pt]
\small Research, writing and Lean formalization by OpenAI Codex}
\date{}
\begin{document}
\maketitle\vspace{-1.6em}
\begin{abstract}
For the three similarities with common ratio $\lambda$ and
translations $0,1,\tau$, we compare the entropy rate at a point of
parameter space with the entropy rate of the same words viewed as
functions on a curve through the point. We answer Question~1.5 of
Rapaport and Varj\'u affirmatively. The loss is at most
$-2\log(1-\exp(-M/(8\pi\ee)))$, where $M$ is the Mahler measure of
$\lambda$. We give examples on which every allowed curve loses at
least $\exp(-CM)$, even for $1/4<\lambda<5/16$. Our proof selects
one space of polynomial relations for all word lengths. Its rank is
preserved by specialization. A bound of Letwin, Reis and Rothvoss
on Gaussian sums controls the remaining relations. For algebraic
$\lambda$ and fixed distinct digits in a number field of degree $d$, the entropy deficit
of independent digits is $O(\exp(-cM^{2/d}))$. The power $2/d$
is optimal for each $d$. We also obtain sharp bounds for dependent
digits and simultaneous bounds for the two entropy losses on a
specified rational graph. For the four maps in Varj\'u's Question~11, the answer is
affirmative for graph components and negative for the entire
zero set of one word equation on $(0,1)\times\mathbb R$.
Two word equations suffice to recover the graph partitions.
\end{abstract}
\section{The question about three maps}\label{sec:intro}

Consider the similarities
\[
       x\longmapsto \lambda x+t,\qquad t=0,1,\tau,\qquad
       (\lambda,\tau)\in(0,1)\times\R.
\]
Given a word $w$ of length $n$ with letters in $\{0,1,2\}$, put
\[
  S_w(X,Y)=\sum_{j=0}^{n-1}X^j
  \bigl(\mathbf{1}_{w_j=1}+Y\mathbf{1}_{w_j=2}\bigr).
\]
The translation part of the composition is $S_w(\lambda,\tau)$.
The linear part is the same for all words of length $n$.
For a nonempty set $D$ of parameters and a sequence of independent
uniform letters let
\[
       H_n(D)=\HH(S_w|_D),\qquad h(D)=\lim_{n\to\infty} H_n(D)/n .
\]
Here $\HH$ denotes discrete Shannon entropy in nats. Two restrictions
give one value if they agree everywhere on $D$. The limit exists
by subadditivity. For a singleton we write $H_n(\lambda,\tau)$ and
$h(\lambda,\tau)$. Throughout, $M=M(\lambda)$ is the Mahler measure
of the primitive integral minimal polynomial of $\lambda$, with
$M=\infty$ for a transcendental parameter.

In the notation of Rapaport and Varj\'u \cite[pp.~4--6]{RV},
$\Gamma$ consists of the vertical lines $X=\lambda_0$ in this
parameter domain and the graphs $Y=R(X)$, where $R$ is meromorphic
in the open unit disc and is the quotient of two power series with
coefficients in $\{-1,0,1\}$. One takes all real arguments in
$(0,1)$ at which the function is finite, including points of
removable cancellation.

\begin{theorem}\label{thm:gap}
For every $(\lambda,\tau)$ there is a single $\gamma\in\Gamma$
through it such that for every $n\ge1$
\begin{equation}\label{eq:main}
       0\le H_n(\gamma)-H_n(\lambda,\tau)\le nG(M),
       \qquad G(M)=-2\log(1-\ee^{-M/(8\pi\ee)}).
\end{equation}
Here $G(\infty)=0$. One can take either the vertical line or the
graph of a rational function given by an actual difference of
words. If $2n<M$, then the two word partitions coincide.
The same choice works simultaneously for every product law
of the letters, with arbitrary marginals, and when both entropies
are conditioned on the same additional record.
\end{theorem}

The function
\[
 g(\lambda,\tau)=\inf_{\gamma\in\Gamma,\ (\lambda,\tau)\in\gamma}
                \bigl(h(\gamma)-h(\lambda,\tau)\bigr)
\]
thus satisfies $g\le G(M)$ for the uniform law. When $g>0$, this reads
\[
       M\le 8\pi\ee\log\frac{1}{1-\ee^{-g/2}}.
\]
The scale of this bound is sharp.

\begin{theorem}\label{thm:sharp}
There are absolute constants $C,c>0$ such that, for every
sufficiently large $T$,
\[
 \ee^{-CT}\le
 \sup_{\substack{1/4<\lambda<5/16,\ 0<\tau<1\\T\le M(\lambda)<\infty}}
                 g(\lambda,\tau)
       \le \sup_{M(\lambda)\ge T} g(\lambda,\tau)\le \ee^{-cT}.
\]
In the lower bound one can require $M(\lambda)\le CT$.
\end{theorem}

\begin{corollary}[Rapaport--Varj\'u, Question 1.5]\label{cor:rv}
For each $\eps>0$ there is $M_*$ such that, writing
$a_\lambda=\min(\log3,\log(1/\lambda))$, the conditions
\[
 h(\lambda,\tau)\le a_\lambda-\eps,\qquad
 h(\gamma)\ge a_\lambda-1/M_*
       \quad\text{for every }\gamma\in\Gamma\text{ through }(\lambda,\tau)
\]
imply $M(\lambda)\le M_*$. This holds on the entire parameter
domain. The infimum of admissible constants is asymptotic to
$1/\eps$ as $\eps\downarrow0$, also with the original restriction
$\eps<\lambda<1-\eps$.
\end{corollary}

\begin{proof}
It suffices that $G(M_*)+1/M_*\le\eps$, since $G$ is strictly
decreasing on $[1,\infty)$. One choice is
\[
 M_*=\max\left\{1,\frac2\eps,\ 8\pi\ee
                  \log\frac1{1-\ee^{-\eps/4}}\right\}.
\]
For small $\eps$ we may take $(1+\eps)/\eps$.
Conversely, at $\tau=1$ and transcendental $\lambda$ the only
loss is the identification of two letters at each step.
Thus $h(\lambda,1)=h_0=\log3-\frac23\log2$. If
$1/M_*>\eps$ and $\eps$ is small, choose such a $\lambda$ with
\[
      h_0+\eps<\log(1/\lambda)<\min(\log3,h_0+1/M_*).
\]
It is bounded away from both endpoints and all the curves have
entropy at least $h_0$. This contradicts the proposed conclusion.
\end{proof}

\subsection{Background and further results}
Breuillard and Varj\'u \cite[Theorem~5 and Proposition~13]{BV}
related entropy to Mahler measure for Bernoulli convolutions.
Varj\'u \cite[Theorem~9]{V19} deduced that large Mahler measure
forces the entropy rate to approach $\log2$.
Feng and Feng \cite[Theorems~1.4 and 6.1]{FF} proved such convergence
for fixed algebraic translations. In \namedref{Section}{sec:fields} we obtain a
rate, sharp in every field degree, and a refinement according to
the extension degree after adjoining $\lambda$. The constants are
uniform over all the probabilities on the given alphabet.

When the translations can vary, even transcendental ratios permit
large losses. The comparison with curves was proposed in
\cite[Question~1.5]{RV} and \cite[Question~17]{V21}. By
\cite[Theorem~1.6]{RV}, \namedref{Corollary}{cor:rv} also gives their route to the
dimension conjecture for the three maps without exact overlaps.
The dimension formula for independent choices on the real line
has since been addressed directly in much greater generality
\cite{OAI,KK}. We use no dimension formula. The entropy comparison
is quantitative at every finite length, including in the presence
of exact overlaps. For the four translations $\pm1\pm\tau$, we distinguish a graph
component from the entire solution set of a word equation. In
\namedref{Remark}{rem:four} and \namedref{Section}{sec:whole} we give a positive answer to the
graph version of Question~11 in \cite{V25} and a counterexample
for entire solution sets. Two simultaneous word equations always
suffice. See also Streck \cite{St}.

The proof separates two effects. First we retain a family of
relations that are cheap in Euclidean covolume. Arbitrary translates
in the \emph{degree} of a polynomial are isometric. Summing many
such translates rules out any rank drop of the retained relations
at $\lambda$. Second, after orthogonal projection away from the
retained part, any lattice of remaining relations has large
covolume in its own span. We group the conditional entropy estimate
by the projected displacement of two words. This gives a Gaussian
sum to which the theorem of Letwin, Reis and Rothvoss
\cite[Corollary~4.4]{LRR} applies. The argument with arbitrary
input laws gives a slower, also sharp, decay. For an individual
rational graph we obtain a complementary pair of bounds by
one-dimensional Gaussian sums alone.

\section{One lift for all lengths}\label{sec:lift}

Let $m\ge1$, $\lambda\in\C$, $a=(a_1,\ldots,a_m)^{\mathsf T}
\in\C^m\setminus\{0\}$. Identify a length-$n$ sequence of integer
rows with
\[
        z(X)=\sum_{j<n}z_jX^j\in\Z[X]^m,\qquad
        A(z)=z(\lambda)a .
\]
All polynomial vector norms without an argument are Euclidean
coefficient norms, so $\|z\|^2=\sum_j\|z_j\|^2$. A \emph{lift} of
$a$ is a column $a(X,y)$ linear in a tuple of free variables $y$
over $\Q(X)$, regular at $\lambda$, with $a(\lambda,y_0)=a$ for
a suitable $y_0$. Its reading
\[
              L(z)=z(X)a(X,y)
\]
is a function. It determines $A(z)$ by specialization. Define
\begin{align}
 \ell&=\dim_{\Q(\lambda)}\spn_{\Q(\lambda)}
                \{a_1,\ldots,a_m\},\quad k=m-\ell+1,\quad B=M^{1/k},
                   \label{eq:scale}\\
 \Psi_{m,D}(B)&=m\big((1+t)\log(1+t)-t\log t\big),\qquad
       t=\frac{2\pi\ee D^2}{mB^2},                                      \label{eq:psi}\\
 \mathcal E_{m,\sigma}(B)&=-m\log\big(1-\exp(-B^2/(16\pi\ee\sigma^2))\big).
                   \label{eq:exp}
\end{align}
The functions are taken by limits at zero diameter, zero variance
or infinite scale. The weaker choice $B=M^{1/m}$ always works.

\begin{theorem}\label{thm:lift}
There is one lift $a(X,y)$ such that the following hold for every
$n\ge1$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{it:list}
On any set of words of diameter at most $D\sqrt n$,
each fibre of $A$ has at most $\exp(n\Psi_{m,D}(B))$ different
$L$-values.
\item\label{it:entropy}
For a finite word law $P$, let
\[
        \Delta_P=\HH_P(L\mid\cD)-\HH_P(A\mid\cD)
                 =\HH_P(L\mid A,\cD)
\]
with an arbitrary additional record $\cD$. On the set in
\textup{(i)} we have $\Delta_P\le n\Psi_{m,D}(B)$.
If a finite comparison law $Q$ satisfies
\begin{equation}\label{eq:sg}
 \E_Q\exp\ang{u,Z-\E_Q Z}\le \exp(\sigma^2\|u\|^2/2)
                 \quad (u\in\R^{mn}),
\end{equation}
then without a diameter restriction,
\[
            \Delta_P\le \KL(P\Vert Q)+n\mathcal E_{m,\sigma}(B).
\]
Here $Z$ denotes the coefficient array. In particular, if the rows
are independent under $P$, each supported on a set of diameter
at most $D$, we may take $Q=P$ and $\sigma=D/2$.
\end{enumerate}
\end{theorem}

For a fixed finite digit set the bound in \hyperref[it:list]{part~\textup{(i)} of Theorem~\ref*{thm:lift}} per letter
is $O((1+\log B)/B^2)$. The bound for independent rows is
$O(\exp(-c B^2))$. In \namedref{Section}{sec:simplex} we match both scales when
$k=m$. All the statements apply to arbitrary length-dependent laws.
For a stationary source we may take $Q$ to be the product of
the one-letter marginals. In that case $\KL(P\Vert Q)$ per letter
converges to the difference between one-letter entropy and entropy
rate. We may instead apply the theorem conditionally in an
environment and average. Only the chosen comparison laws need to
satisfy \eqref{eq:sg}. In particular, there is no independence
requirement after revelation of the record.

\begin{remark}
A lift can leave more than one free translation. Its kernel consists
of relations that hold identically in the free variables. Even over
the real line it is useful to keep the lift in this form. For
example, one can set a specified nonzero translation to its actual
value if the other free coordinates still range freely and the
chosen translation is among the free coordinates.
\end{remark}

\section{Heights of coefficient spaces}\label{sec:ht}

For a rational subspace $V$ of a standard Euclidean coefficient
space we use the same symbol for its rational points and its real
span. Put
\[
              \hts(V)=\log\vol(V\cap\Z^s),\qquad \hts(0)=0
\]
in ambient dimension $s$. Every covolume is intrinsic to the span.
The Gram determinant of an integral lattice basis is a positive
integer. Hence heights are nonnegative and have only finitely many
possible values in any bounded interval. For rational $W\le V$ the
lattice obtained by projecting $V\cap\Z^s$ orthogonally off $W$ has
log covolume $\hts(V)-\hts(W)$. Indeed, the kernel lattice is
primitive, so one can extend its basis to a basis of the whole
lattice, and then project the remaining vectors.

\begin{lemma}\label{lem:split}
Given a rational space $K$ and $B>0$, choose a minimum-dimensional
minimizer $V\le K$ of
\begin{equation}\label{eq:minimum}
                      \hts(V)-(\dim V)\log B.
\end{equation}
Such a choice exists. For some $\eta>0$ it satisfies
\begin{equation}\label{eq:inside}
 \hts(V)-\hts(W)\le (\dim V-\dim W)(\log B-\eta)
                      \qquad(W\le V).
\end{equation}
For $\pi$ the projection off $V$, the lattice
$\Lambda=\pi(K\cap\Z^s)$ has
\begin{equation}\label{eq:outside}
             \vol(\Lambda')\ge B^{\rk\Lambda'}
                         \qquad(\Lambda'\le\Lambda).
\end{equation}
\end{lemma}

\begin{proof}
Existence follows by minimizing first in each dimension.
For a proper $W\le V$ the comparison in \eqref{eq:minimum} is
strict by the dimension tie-break. In each smaller dimension
the minimum height is attained. This gives a positive margin
in \eqref{eq:inside}. For the other assertion, saturate $\Lambda'$
in its span, which can only decrease its covolume. Its preimage
in $K$ spans a rational $W$ containing $V$, and its log covolume
is $\hts(W)-\hts(V)$. Now compare $V$ with $W$.
\end{proof}

We record how to use \eqref{eq:inside} repeatedly without paying
for directions already generated.

\begin{lemma}\label{lem:transport}
Let $S$ be a rational space in the target of an integral linear
map $T$ of Euclidean operator norm at most $C>0$. Put $S'=S+TV$
and $W=V\cap T^{-1}S$. Then with $d=\dim S'-\dim S=\dim V-\dim W$,
\begin{equation}\label{eq:transport}
      \hts(S')-\hts(S)\le\hts(V)-\hts(W)+d\log C.
\end{equation}
In particular, a sum of any finite number of images of spaces
satisfying \eqref{eq:inside}, with common $B,\eta,C$, has height
at most its dimension times $\log(BC)-\eta$.
\end{lemma}

\begin{proof}
The induced isomorphism $V/W\to S'/S$ has norm at most $C$ for
the quotient Euclidean metrics. It sends the projected source
lattice into the projected target lattice, by integrality. Its
$d$-volume dilation is at most $C^d$, and the image lattice has
finite index in the target. This proves \eqref{eq:transport}.
For the last assertion begin at $S=0$ and telescope. The spaces
and maps may be repeated.
\end{proof}

Let $\Mah(f)$ denote the Mahler measure of a nonzero complex
polynomial $f$. We write $\dd z$ for normalized Haar measure on
$\T$. We will use
\begin{equation}\label{eq:jensen}
 |\operatorname{lc} f|\le
 \Mah(f)=\exp\int_\T\log|f(z)|\,\dd z
      \le\left(\int_\T|f(z)|^2\dd z\right)^{1/2}=\|f\|.
\end{equation}
Here the first inequality follows from Jensen's formula and the
last equality is Parseval's identity.

\begin{lemma}\label{lem:scalar}
Suppose that $\lambda$ is algebraic. A lattice of integral
polynomial rows of rank $d$ such that every coordinate of every
row vanishes at $\lambda$ has covolume at least $M^d$.
\end{lemma}

\begin{proof}
First use one column. Take an integral basis of the lattice with
strictly increasing polynomial degrees. This is obtained by taking
a generator of the image under the highest nonzero coefficient
functional, and recursing on its kernel. Every row is divisible
in $\Z[X]$ by the primitive minimal polynomial $P$, by Gauss's
lemma. On subtracting the real orthogonal projection onto the
earlier rows it is still $P$ times a real polynomial whose leading
coefficient is a nonzero integer. By multiplicativity and
\eqref{eq:jensen}, each orthogonal residual has length at least
$M$. Multiply these lengths.

For several columns project onto the first column. The lattice in
the kernel and the projected lattice lie in the corresponding
integer arrays. The product of their covolumes is at most the
original covolume, since the projection on the Euclidean quotient
has norm at most one. Apply the one-column result and induct.
\end{proof}

In particular, if $S$ is a rational space and $J$ its intersection
with a coordinate subspace, then $\hts(S)\ge\hts(J)$ by projecting
onto the other coordinates, where an integral lattice has
covolume at least one. This comparison uses the coordinate
subspace assumption.

\section{Rank at the parameter}\label{sec:rank}

For each $n$ let
\[
        K_n=\{f\in\Q[X]_{<n}^m:f(\lambda)a=0\}.
\]
For algebraic $\lambda$ apply \namedref{Lemma}{lem:split} to $K_n$ with
$B$ as in \eqref{eq:scale}, obtaining $V_n$. For transcendental
$\lambda$ put $V_n=K_n$. Set
\[
       U=\spn_{\Q(X)}\bigcup_{n\ge1} V_n,\qquad
       r=\dim_{\Q(X)} U .
\]
Although the minimization takes place separately for every $n$,
only finitely many of the spaces are required to generate $U$.

\begin{proposition}\label{prop:rank}
There is a basis of $U$ consisting of integral polynomial rows
from the $V_n$ which still has rank $r$ at $\lambda$. In particular
$r\le m-\ell$.
\end{proposition}

\begin{proof}
Assume $r>0$. Take a finite collection of the $V_n$ generating
$U$ and choose $r$ columns onto which $U$ projects isomorphically.
Let $l$ be the largest length used. For $N\ge l$ put $S_N$ equal
to the rational sum, in the selected columns, of these spaces
multiplied by $X^j$ for all $0\le j\le N-l$. These operations
are coordinate projection, padding and shift. They are integral
and have norm at most one. We have
\begin{equation}\label{eq:shifts}
           r(N-l+1)\le\dim S_N\le rN.
\end{equation}
Indeed, all these shifts of $r$ projected rows independent over
$\Q(X)$ are independent over $\Q$. If $\lambda$ is algebraic,
\namedref{Lemma}{lem:transport} yields
\begin{equation}\label{eq:shiftupper}
             \hts(S_N)\le(\dim S_N)(\log B-\eta)
\end{equation}
for a single $\eta>0$, the minimum over our finite collection.
We may suppose $\log B-\eta\ge0$ by \eqref{eq:inside} applied to
a nonzero member.

Write $r-s$ for the rank at $\lambda$ of the projected collection.
It is at most $m-\ell$ since all the original
values lie in the kernel over $\Q(\lambda)$ of $v\mapsto va$.
Suppose $s\ge1$. Select $s$ of the $r$ columns whose coordinate
space meets the projected value space only at zero, by taking
the complement of pivot columns. This works for all of $S_N$,
since evaluation of a shift multiplies by a scalar. Intersecting
$S_N$ with the polynomial arrays supported in just these $s$
columns gives $J_N$ with
\begin{equation}\label{eq:intersection}
       \dim J_N\ge sN-r(l-1),\qquad f(\lambda)=0\quad(f\in J_N).
\end{equation}
For a transcendental $\lambda$ this is impossible for large $N$.
Otherwise \namedref{Lemma}{lem:scalar} and the coordinate comparison give
\[
 (sN-r(l-1))\log M\le \hts(J_N)\le \hts(S_N)
                                     \le rN(\log B-\eta).
\]
Dividing by $N$ and taking the limit gives
$s\log M\le r(\log B-\eta)$. But $r\le m-\ell+s\le ks$ and
$\log M=k\log B$. This is impossible. Hence $s=0$.
Select rows with a nonsingular minor at the point and clear
denominators.
\end{proof}

Solve the equations from \namedref{Proposition}{prop:rank} in the pivot coordinates,
leaving all other coordinates free. This gives the promised
$a(X,y)$ with coefficients regular at $\lambda$. The free
coordinates of $a$ give the specialization $y_0$. We have
\[
       f\in U\quad\Longleftrightarrow\quad f(X)a(X,y)=0
                     \qquad(f\in\Q(X)^m).
\]
For transcendental $\lambda$ this already proves
\namedref{Theorem}{thm:lift}, since all point relations are retained.
For algebraic $\lambda$, write $\pi_n$ for orthogonal projection
off $V_n$. Equality of $\pi_n$ on two integer words implies
equality of $L$, and any two with the same $A$ have their
projections separated by an element of
\[
       \Lambda_n=\pi_n(K_n\cap\Z^{mn}).
\]
By \namedref{Lemma}{lem:split}, every sublattice of $\Lambda_n/B$ has
covolume at least one. This is weak stability in the sense of
\cite{LRR}. All statements here concern the real span of the
lattice. That span may have dimension strictly less than
$\dim V_n^\perp$.

\section{Counting and entropy in the quotient}\label{sec:gaussian}

We use \cite[Corollary~4.4, equation (4.6)]{LRR} in the form
\begin{equation}\label{eq:lrr}
       \sum_{v\in\Lambda}\exp(-\pi\|v\|^2/s^2)
           \le (1-\exp(-1/(2\ee s^2)))^{-d},\qquad s>0,
\end{equation}
for a weakly stable lattice of rank $d$, in an orthonormal
identification of its span with $\R^d$. For $d=0$ both sides are
one.

\subsection{A list in a point fibre}
Fix a word in the fibre. Subtract its projection from the projections
of the other words. The resulting set, including zero, lies in
$\Lambda_n$ in the ball of radius $D\sqrt n$. Its cardinality bounds
the number of $L$-values. By \eqref{eq:lrr} for $\Lambda_n/B$ the
normalized logarithm of that cardinality is at most
\[
 \frac{\pi D^2}{B^2 s^2}-m\log(1-\ee^{-1/(2\ee s^2)})
            =m(tu-\log(1-\ee^{-u})),\qquad u=\frac{1}{2\ee s^2},
\]
where $t$ is given in \eqref{eq:psi}. For $D>0$ set
$u=\log(1+1/t)$. This proves \namedref{Theorem}{thm:lift}\textup{(i)}.
Zero diameter is immediate. The conditional entropy bound follows
from the size of the list.

\subsection{An estimate using the law}
We give the next calculation separately as it also applies when
the lattice can be estimated by a simpler method. Let
$Y=\Pi Z$ for an orthogonal projection in a Euclidean space.
Suppose $A$ is any function of the input and, within each value of
$A$, all differences of $Y$ belong to a lattice $\Lambda$.
For finite laws $P,Q$ write $p_{xy},q_{xy}$ for the respective
joint probabilities of $A=x,Y=y$, and put $p_x=\sum_y p_{xy}$.

\begin{lemma}\label{lem:affinity}
If \eqref{eq:sg} holds with $\sigma>0$, then
\begin{equation}\label{eq:affinity}
 \HH_P(Y\mid A)-\KL(P\Vert Q)
 \le \log\sum_x\left(\sum_y\sqrt{q_{xy}}\right)^2
 \le \log\sum_{v\in\Lambda}\exp(-\|v\|^2/(8\sigma^2)).
\end{equation}
\end{lemma}
\begin{proof}
We can suppose $P\ll Q$. Data processing for relative entropy
and Jensen's inequality give
\begin{align*}
 \HH_P(Y\mid A)-\KL(P\Vert Q)
 &\le 2\sum_{p_{xy}>0}p_{xy}
                   \log\frac{\sqrt{p_xq_{xy}}}{p_{xy}}\\
 &\le 2\log\sum_x\sqrt{p_x}\sum_y\sqrt{q_{xy}} .
\end{align*}
Cauchy--Schwarz over $x$ proves the first inequality.

Here is a one-sided proof of the second inequality. Let $\cS_x$
be the set of $y$ with $q_{xy}>0$, let $\bar y=\E_QY$, and put
$w(y)=\exp(-t\|y-\bar y\|^2/2)$ with $t=1/(2\sigma^2)$.
Let $F$ be the union over $x$ of the finite sets
$\cS_x-\cS_x$. Cauchy--Schwarz gives
\begin{align*}
 \sum_x\left(\sum_y\sqrt{q_{xy}}\right)^2
 &\le\sum_{x,y}q_{xy}\sum_{y'\in\cS_x}\frac{w(y')}{w(y)}\\
 &\le\sum_{v\in F}\ee^{-t\|v\|^2/2}
                 \E_Q\ee^{t\ang{\bar y-Y,v}}
 \le\sum_{v\in F}\ee^{-\|v\|^2/(8\sigma^2)} .
\end{align*}
In the last step we used \eqref{eq:sg} and contraction under projection.

Equivalently one may bypass the square roots. Given $x$, assign
probabilities proportional to $w$ on $\cS_x$. The mean negative
logarithm of the assigned probability under $P$ is at least
$\HH_P(Y\mid A)$. Subtracting $\KL(P\Vert Q)$ leaves at most the
logarithm of $\sum_{x,y}q_{xy}\sum_{y'\in\cS_x} w(y')/w(y)$,
by Jensen. With an extra record one restricts the list to the
compatible outputs.
\end{proof}

\begin{proof}[Completion of the proof of \namedref{Theorem}{thm:lift}]
Take $\Pi=\pi_n$, $\Lambda=\Lambda_n$ and note that
$\Delta_P\le\HH_P(Y\mid A)$, even with the extra record.
Apply \eqref{eq:lrr} to $\Lambda_n/B$ with
$s^2=8\pi\sigma^2/B^2$ and use $\rk\Lambda_n\le mn$.
If $\sigma=0$ the comparison law is concentrated on one word,
which settles this case. For independent rows, the range of
$\ang{u_j,Z_j}$ has length at most $D\|u_j\|$. Hoeffding's
lemma and multiplication of the resulting moment estimates
give \eqref{eq:sg} with $\sigma^2=D^2/4$.
\end{proof}

\begin{remark}\label{rem:variance}
For entropy alone $D^2$ in \eqref{eq:psi} can be replaced by
$\E_P\|Z-\E_P Z\|^2/n$. Indeed, on each point fibre use the
Gaussian comparison for the entropy of $Y$, centered at its
conditional mean. For a lattice translate the Gaussian sum is at
most the centered lattice sum, by Poisson summation, also when the
center is off the affine span. The Gibbs inequality gives the
logarithm of this sum plus the conditional second moment about
the center times $\pi/(B^2s^2)$. Average and use the variance
decomposition and contraction under projection. Optimize as above.
\end{remark}

\section{Recovering an allowed graph}\label{sec:graphs}

\begin{proof}[Proof of \namedref{Theorem}{thm:gap}]
Use the rows $0,(1,0),(0,1)$ and the column $a=(1,\tau)^{\mathsf T}$.
We may take $m=2$, $B=\sqrt M$, $D=\sqrt2$ and
$\sigma^2=1/2$ in \namedref{Theorem}{thm:lift}. If $L$ is injective on
the ternary words at every length, take the vertical line. Its
reading is a function of the word, which is determined by $L$,
and it determines $A$.

Otherwise, at some length a pair of distinct words has the same
$L$-value. Their polynomial difference $(P,Q)$ is nonzero and
belongs to $U$. Thus $r=1$. By \namedref{Proposition}{prop:rank} the line $U$
has a polynomial generator $(P_0,Q_0)$ nonzero at $\lambda$.
Since $P_0(\lambda)+\tau Q_0(\lambda)=0$, necessarily
$Q_0(\lambda)\ne0$. In particular
\[
           R=-P/Q=-P_0/Q_0
\]
is regular there and takes the value $\tau$. The coefficients of
$P,Q$ are in $\{-1,0,1\}$, so this gives an allowed curve. Even if $P(\lambda)=Q(\lambda)=0$, the original pair
witnesses admissibility and the reduced function gives the value
at the parameter. The lift has
one free coordinate, which we can set equal to one in the first
position. Equality of readings is exactly equality on the graph,
by the identity principle. Now \eqref{eq:exp} gives
\eqref{eq:main}. All comparisons of readings are deterministic
and all choices were made on the full alphabet. This proves the
assertion about laws and records as well. If $2n<M<\infty$, every
projected point relation arising from words has squared norm at most
$2n$. By the rank-one case of weak stability, a nonzero such vector
would have squared norm at least $B^2=M$. Thus these point
relations already give equality on the selected curve.
\end{proof}

\begin{corollary}\label{cor:unique}
Under any product law at length $n$, there is at most one
nonvertical graph through a given point on which the word
entropy drops by more than $nG(M)$, even if additional records
are supplied. The vertical line itself loses at most
$n\mathcal E_{2,1/\sqrt2}(M)$ of word entropy.
\end{corollary}
\begin{proof}
Two distinct nonvertical graphs together determine the word.
Indeed, a nonzero difference of words cannot vanish identically
on both. Given either graph, therefore, the missing word information
is at most the loss in passing from the other graph to the point.
Apply the graph choice in the preceding proof. In its injective
case the entire word loses at most $nG(M)$ at the point. This
argument uses the same record throughout. For the vertical line,
both scalar coefficient polynomials evaluated at $\lambda$ are
known. The kernel lattice divided by $M$ is weakly stable by
\namedref{Lemma}{lem:scalar}. Use \namedref{Lemma}{lem:affinity} with the identity
projection and \eqref{eq:lrr}. Transcendental parameters have
injective vertical reading.
\end{proof}

\begin{remark}[Four maps]\label{rem:four}
For the uniform choices $\pm1\pm\tau$ considered in
\cite[Section~4]{V25}, a deterministic translation and a factor of
two reduce the digits to two independent fair bits. Thus we can
take $\sigma^2=1/4$. If the point entropy rate is smaller than
$\log4-\mathcal E_{2,1/2}(\sqrt M)$, an actual word equation has
a rational graph component through the point on which the rate
is at most
\[
          h(\lambda,\tau)-2\log(1-\exp(-M/(4\pi\ee))).
\]
Indeed, the injective alternative in the preceding proof would
contradict the strict inequality. This gives the dichotomy of
\cite[Question~11]{V25} with graph components as curves.
For example, given a deficit $\eps$ below
$\min(\log4,\log(1/\lambda))$, the graph retains a deficit at least
$\eps/2$ once $M$ is sufficiently large. Compare the earlier
threshold in \cite[Theorem~1.3.2]{St}. A distinction about terminology
matters here. The discussion following Definition~10 of \cite{V25}
also calls a solution set of a single word equation a curve.
Such a set can be a union of the graph and additional vertical
lines coming from common zeros. In \namedref{Section}{sec:whole} we show that
the answer changes when the entire union is used. The family $\Gamma$ in
\cite{RV} explicitly lists graphs and vertical lines separately.
\end{remark}

\section{Two bounds for a specified rational graph}\label{sec:trade}

Here we give a direct estimate that does not use
\eqref{eq:lrr}. For $s>0$ and a fixed variance parameter
$\sigma^2>0$ put
\[
        \theta_\sigma(s)=\sum_{j\in\Z}
                         \exp(-s^2 j^2/(8\sigma^2)).
\]
Set $\theta_\sigma(\infty)=1$ by continuity.
Write the graph as $P+YQ=0$, where $R=(P,Q)$ is a pair of coprime
polynomials over $\Q$ with integer coefficients of joint content
one, $Q\ne0$. Define its size by
\begin{equation}\label{eq:b}
       b=b(R)=\exp\int_\T\log\sqrt{|P(z)|^2+|Q(z)|^2}\,\dd z,
       \qquad l=\max(\deg P,\deg Q).
\end{equation}
This is independent of the sign of the primitive pair and $b\ge1$
by \eqref{eq:jensen}. Distinct rational graphs through a common
point have $b_1 b_2\ge M$, since the determinant of their rows
is a nonzero integer polynomial vanishing at $\lambda$, of
Mahler measure at most $b_1 b_2$.

\begin{theorem}\label{thm:two}
For integer row pairs with law satisfying \eqref{eq:sg}, let $W$
denote the coefficient array and $L_R$ its reading on this graph
through $(\lambda,\tau)$. Let $A$ be the point reading. Then
\begin{align}
       \HH(W\mid L_R)&\le n\log\theta_\sigma(b),\label{eq:first}\\
       \HH(L_R\mid A)&\le (n+l)\log\theta_\sigma(M/b).
                                                    \label{eq:second}
\end{align}
In particular for the independent uniform ternary words, if
$d_1=\log3-h(\gamma)$ and $d_2=h(\gamma)-h(\lambda,\tau)$ are both
positive, then with an absolute $C$,
\begin{equation}\label{eq:two-gaps}
                  M\le C\sqrt{\log(C/d_1)\log(C/d_2)} .
\end{equation}
\end{theorem}

\begin{proof}
A rank-$d$ lattice with an ordered basis whose Gram--Schmidt
lengths are at least $s$ has Gaussian sum at the scale on the
right of \eqref{eq:affinity} at most $\theta_\sigma(s)^d$.
Indeed, sum first in the first integral coefficient, keeping
all subsequent ones fixed. Along the first basis direction the
one-dimensional Gaussian sum is translated, and is bounded by
the untranslated one by Poisson summation. Project off this
direction and repeat.

The integral graph relations are exactly the polynomial multiples
$TR$ with $T\in\Z[X]$. This follows from coprimality over $\Q[X]$
and the joint content condition, by reducing any putative
denominator prime by prime. There are at most $n$ independent
relations of length $n$. In increasing degree of the multiplier,
an orthogonal residual is $T'R$ with $T'$ real and leading
coefficient a nonzero integer. Parseval, the geometric mean
bound and \eqref{eq:b} give $\|T'R\|\ge b$. Apply
\namedref{Lemma}{lem:affinity} with the identity projection and graph
reading as the first variable.

For the second inequality, project the integral point relations
orthogonally off the real span of the integral graph relations at
length $n$. This span is the real kernel of $f\mapsto\det(f,R)$
on coefficient rows of length $n$, since the equations are
rational. On the projected lattice the determinant map is
injective and its values are still integral polynomials of
degree less than $n+l$, vanishing at $\lambda$. For transcendental
$\lambda$ this lattice is zero. In the algebraic case take an
echelon basis of the image in strictly increasing polynomial
degrees and lift it to the projected lattice. For each orthogonal
residual $g$ the argument of \namedref{Lemma}{lem:scalar} gives
$\Mah(\det(g,R))\ge M$. On the other hand,
\[
       \Mah(\det(g,R))\le b\exp\int_\T\log\|g(z)\|\,\dd z
                          \le b\|g\|.
\]
All Gram--Schmidt lengths are at least $M/b$. The projection
determines the graph reading, so \namedref{Lemma}{lem:affinity} finishes
the finite estimates.

For the last assertion set $\sigma^2=1/2$. For $t\ge1$ one has
$\log\theta_\sigma(t)\le C_0\exp(-t^2/4)$ by geometric summation.
Both entropy losses per letter are at most $\log3$, which extends
the exponential bounds to $0<t<1$ at the cost of an absolute
constant. Apply the two inequalities with $t=b,M/b$ and
multiply the bounds on their squares.
\end{proof}

\section{Examples with two independent scales}\label{sec:ex}

We will use the flat Littlewood polynomial theorem
\cite{BBMST}. For each sufficiently large $s$ there exists
a polynomial of length $s$ (degree $s-1$) with coefficients
$\pm1$ and with modulus between $c_0\sqrt s$ and $C_0\sqrt s$
everywhere on the unit circle, for absolute positive constants.
Prescribing a bounded number of signs changes the values by a
bounded amount and is harmless after adjusting the constants.

\begin{theorem}\label{thm:two-scales}
Let $p\le q$ be sufficiently large powers of two. There are
parameters $1/4<\lambda<5/16,\ 0<\tau<1$, and a rational graph
$\gamma_R\in\Gamma$ through them, such that
\[
   M\asymp \sqrt{pq},\quad b(R)\asymp\sqrt p,\qquad
   \log3-h(\gamma_R)=\exp(-\Theta(p)),\quad
   h(\gamma_R)-h(\lambda,\tau)=\exp(-\Theta(q)).
\]
Furthermore $g(\lambda,\tau)=\exp(-\Theta(q))$. The constants
are absolute.
\end{theorem}

\begin{proof}
Choose flat polynomials $A_0,B_0$ of lengths $p,q$ respectively,
both with first eight coefficients $+1,-1,\ldots,-1$ in increasing
degree. We need an even polynomial $C_0$ with coefficients
$0,\pm1$ of degree $p+q-2$ satisfying
\begin{equation}\label{eq:even}
       C_0\equiv(1+X)^{p+q-2}\pmod2,\qquad
       C_0(1)\equiv 2\pmod4,\qquad
       \max_{\T}|C_0|\ll\sqrt p .
\end{equation}
For $p=q$ take $D(X^2)$ with $D$ flat of length $p$.
For $p<q$ take $D(X^2)+X^q E(X^2)$ with $D,E$ flat of length
$p/2$. The two supports are disjoint. The first congruence
follows in characteristic two from
$(1+X)^q=1+X^q$ and
$(1+X)^{p-2}=\sum_{0\le j<p/2}X^{2j}$, using $2p$ in place of
$p$ for the equal case. In each case choose the first eight even
coefficients positive. There are $p$ nonzero coefficients in
all, so a flip of the final sign if necessary gives the second
congruence.

Put $F=A_0 B_0-XC_0$. It has degree $p+q-1$, leading coefficient
$\pm1$ and
\[
           F\equiv (1+X)^{p+q-1}\pmod2,\qquad F(1)\equiv2\pmod4.
\]
Indeed the first product reduces to $(1+X)^{p+q-2}$ and
$A_0(1), B_0(1)$ are even. Thus $F(X+1)$ is Eisenstein at two.
On the unit circle $|F|\asymp\sqrt{pq}$, since the subtracted
term is $O(\sqrt p)$. We have
\[
 F(1/4)\ge 4/9-4/15>0,\qquad
 F(x)\le \left(\frac{1-2x+2x^8}{1-x}\right)^2
                -x\frac{1-2x^{16}}{1-x^2}<0
                 \quad\text{at }x=5/16.
\]
These inequalities use only geometric tails and the prescribed
signs. Both first factors are positive throughout this interval.
Take a root $\lambda$ between the endpoints. By irreducibility
$M=\Mah(F)\asymp\sqrt{pq}$. Put $\tau=\lambda^q A_0(\lambda)$,
which is strictly between zero and one. Consider the two rows
\[
           R=(X^q A_0,-1),\qquad
           S=(-X^{q+1}C_0,B_0).
\]
They give relations at the point with determinant $X^q F$.
Each row is the difference of two ternary words of length
$L=p+2q$ since its two coordinates have disjoint supports.
The graph of $R$ has $b(R)\asymp\sqrt p$. Hence the upper
estimates for the two differences follow from \namedref{Theorem}{thm:two}.

Any allowed graph misses at least one of the relations, in the
sense that it fails to satisfy it identically, by the determinant.
The vertical line misses $R$. Take a missed pair and split a word
of length $lL$ into $l$ consecutive $L$-blocks. Reveal which
blocks are members of this pair, and reveal all unmarked blocks
completely. The record determines the point reading. The remaining
decisions are independent fair bits and the function on the curve
distinguishes all of them. In fact the difference between two
such functions is the missed relation times
$\sum_{j<l}c_jX^{jL}$, $c_j\in\{0,\pm1\}$, not all zero.
On a graph this uses the meromorphic identity principle. On the
vertical line it uses $\lambda^L<1/2$. By conditioning on this
record in addition to the point, we obtain
\[
         h(\gamma)-h(\lambda,\tau)
                    \ge 2\cdot 3^{-L}(\log2)/L
                      \quad\text{for every such curve }\gamma .
\]

Finally, the deficit on the graph of $R$ itself can be much
larger than this. In each interval of length $2q$ use starts
$j=0,p,\ldots,q-p$. For each start prescribe only the one site
$j$ and the $p$ sites from $j+q$ to $j+q+p-1$. These sets are
pairwise disjoint, and each carries two patterns differing by
the shifted $R$. Mark the occurrences as above and reveal all
other digits. This time the record determines the graph reading,
while the choices cost one bit each in the word. The deficit
is at least $2\cdot3^{-(p+1)}(\log2)/(2p)$. This proves all
the lower estimates.
\end{proof}

Taking $p=q$ gives \namedref{Theorem}{thm:sharp}. Given a large $T$, choose
the smallest power of two above $T$ divided by the uniform
lower constant in $M\asymp p$. This ensures $T\le M\ll T$.
Allowing $q/p$ to grow gives the matching examples for
\eqref{eq:two-gaps}.

\section{Fixed translations}\label{sec:fields}

There is a useful gain when the arithmetic of the alphabet is
fixed. Let $\mathcal A\subset\C$ be a fixed finite set of
distinct digits with at least two elements. Choose $t_0\in\mathcal A$
and write
\begin{equation}\label{eq:field}
          t-t_0=\sum_{\nu=1}^u c_{t,\nu}\,w_\nu,\qquad
           c_{t,\nu}\in K,\qquad t\in\mathcal A ,
\end{equation}
where the $w_\nu$ are linearly independent over $\overline\Q$
and $K$ is a number field of degree $d$. This is always possible
by choosing a basis over $\overline\Q$ and adjoining the finitely
many coordinates. For digits in $K$ simply use $w_1=1$. For
algebraic $\lambda$, write $e=[K(\lambda):\Q(\lambda)]$.

\begin{theorem}\label{thm:fixed}
There are constants $c,C>0$ depending only on the fixed data in
\eqref{eq:field} such that for any independent digits $T_j$ in
$\mathcal A$, any algebraic $\lambda$ and any $n$,
\begin{equation}\label{eq:fixed}
   \sum_{j<n}\HH(T_j)-\HH\left(\sum_{j<n}\lambda^j T_j\right)
              \le Cn\exp(-cM^{2e/d}).
\end{equation}
With arbitrary dependence, the logarithm of the largest number
of words giving one sum is at most
$Cn(1+\log M)M^{-2e/d}$. If all the translations are algebraic
and $\lambda$ is transcendental, the reading is injective.
\end{theorem}

\begin{proof}
Choose a $\Q$-basis $\beta_1,\ldots,\beta_d$ of $K$. After a common
denominator is cleared, every digit in \eqref{eq:field} is encoded
injectively by $u$ rows in $\Z^d$. Since $\lambda$ is algebraic,
equality of sums is equivalent to the vanishing of the $u$
separate differences in $K(\lambda)$. In each copy of the
coefficient space the point relation is
\begin{equation}\label{eq:K}
                  \sum_{i=1}^d f_i(\lambda)\beta_i=0 .
\end{equation}
Choose an integer $J\ge1$ such that multiplication by each
$J\beta_i$ in this basis has an integral matrix. Let $C_0\ge1$
bound their operator norms. We claim that the integral lattice
of \eqref{eq:K} divided by $B_0=M^{e/d}/C_0$ is weakly stable.

Apply \namedref{Lemma}{lem:split} at scale $B_0$. If a nonzero minimizing
space $V$ occurs at length $l$, identify its rows with polynomials
in $K[X]$. Form $S_N$ by taking the sum over $\Q$ of the images
under multiplication by $X^jJ\beta_i$ with $0\le j\le N-l$,
$1\le i\le d$. These are again relations in \eqref{eq:K}.
For any nonzero $f\in V$, the $d(N-l+1)$ products of $f$ with
these monomials times basis elements are independent over $\Q$,
by cancellation in $K[X]$. By \namedref{Lemma}{lem:transport},
\[
         \hts(S_N)\le dN(\log(B_0C_0)-\eta)
\]
for some $\eta>0$, since the coefficientwise multiplications have
norm at most $C_0$. Here $\log(B_0 C_0)-\eta\ge0$ by
\eqref{eq:inside} with $W=0$, since $V\ne0$ and $C_0\ge1$. The $\Q(\lambda)$-span of the $\beta_i$ is
$K(\lambda)$, being a finite-dimensional subalgebra of a field
containing both fields. Restrict to $e$ coordinates for which
the $\beta_i$ are independent over $\Q(\lambda)$. The intersection
has dimension at least $eN-d(l-1)$, and its entries all vanish
at $\lambda$. By \namedref{Lemma}{lem:scalar},
\[
       (eN-d(l-1))\log M\le dN(\log(B_0 C_0)-\eta).
\]
The limit contradicts the definition of $B_0$. Hence $V=0$ at
every length and the claim follows from \eqref{eq:outside}.

Gaussian sums multiply over the $u$ copies. Thus the proof of
\namedref{Theorem}{thm:lift} works with scale $B_0$, $ud$ columns and the
identity projection. The encoded alphabet has fixed diameter,
which gives both bounds, increasing $C$ for bounded $M$.
The transcendental assertion follows by comparing coefficients.
\end{proof}

\begin{proposition}\label{prop:fixedsharp}
For each $d\ge2$, the fixed alphabet $\{0,1,2^{1/d}\}$ with
equal weights has a sequence of real parameters $0<\lambda<3/4$
with $M\to\infty$ and entropy rate deficit at least
$\exp(-C_d M^{2/d})$. For $d=1$ this holds for $\{0,1\}$.
\end{proposition}
\begin{proof}
Let $N$ be a large power of two. Take a length-$N$ flat polynomial
$A$ with its first eight signs positive. Put $\alpha=2^{1/d}$
and $F=A^d-2$. Modulo two we have $F=(1+X)^{d(N-1)}$.
For $d\ge2$, $F(1)\equiv2\bmod4$ since $A(1)$ is even.
For $d=1$ first arrange $A(1)\equiv0\bmod4$ by a possible
change of the final sign. Thus $F$ is irreducible by Eisenstein
after shifting. Since $A(0)=1$ and $A(3/4)>2$ by the initial
signs and a geometric tail estimate, choose a root $\lambda$
with $A(\lambda)=\alpha$ in the indicated interval. Now
$M\asymp_d N^{d/2}$ by flatness, and $K=\Q(\alpha)$ has degree
$d$ and is contained in $\Q(\lambda)$, so $e=1$.
The relation $A-\alpha$ is the difference of two length-$N$
words. Its constant coefficient is $1-\alpha$, which for $d=1$
is $-1$. By marking these two words in disjoint blocks the
entropy rate deficit is at least
$2|\mathcal A|^{-N}(\log2)/N$, as required.
\end{proof}

For these fixed alphabets the threshold on $M$ for an entropy
deficit below $\eps$ has order $(\log(1/\eps))^{d/2}$. For the
lower bound choose $N$ the largest power of two below a small
constant times $\log(1/\eps)$. In the upper bound $e\ge1$ suffices.
The assumption on $\lambda$ in \namedref{Theorem}{thm:fixed} for arbitrary
complex alphabets matters. With fixed transcendental $\tau\in(0,1)$
and digits $0,1,\tau$, the choice $\lambda=\tau$ already gives
an exact overlap.

\section{Sharp bounds in any number of columns}\label{sec:simplex}

We conclude with a family in which changing the translations as
well as the ratio realizes the worst exponent for every $m$.
A useful estimate for their point entropy is the following.

\begin{lemma}\label{lem:adj}
Let $R$ be a square $m\times m$ polynomial matrix over $\Z$ with
nonzero determinant. Suppose $\ker R(\lambda)=\C a$ for a nonzero
column $a$. Put $C_R=\max_{z\in\T}\|\adj R(z)\|_{\rm op}$.
Then the lattice of point relations in every length divided by
$M/C_R$ is weakly stable.
\end{lemma}
\begin{proof}
The map $f\mapsto f\adj R$ is injective and has norm at most
$C_R$ by Parseval. For a point relation $f$, all coordinates of
the image vanish at $\lambda$ since the columns of $\adj R(\lambda)$
lie in the kernel. The image of a rank-$l$ integral sublattice
therefore has covolume at least $M^l$ by \namedref{Lemma}{lem:scalar}.
The original covolume is at least $(M/C_R)^l$.
\end{proof}

\begin{theorem}\label{thm:simplex}
For each $m\ge1$ and every sufficiently large power of two $N$
there are $1/3<\lambda<4/5$ and $a\in\R^m$ with
$M\asymp_m N^{m/2}$ and $\ell=1$ in \eqref{eq:scale}, with the
following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For independent uniform digits on $\{0,e_1,\ldots,e_m\}$,
every lift as in \namedref{Section}{sec:lift} satisfies
\[
  \exp(-C_m N)\le h(L)-h(A)\le \log(m+1)-h(A)\le \exp(-c_m N)
\]
with positive constants depending only on $m$.
\item With digits from $\{0,\pm e_1,\ldots,\pm e_m\}$, there is
one stationary ergodic law with $h(A)=0$ and
$h(L)\ge (\log N)/(3mN)$ for every lift. In length $3N$ the
zero fibre alone has at least $N$ different readings under each
lift.
\end{enumerate}
Here $h$ denotes the limit of the entropies divided by word length.
It exists by subadditivity for each of these stationary laws.
\end{theorem}
\begin{proof}
Take the least power of two $k_0\ge m$ and choose
$d_i\in\{1,2\}$ with $\sum_{i=1}^m d_i=k_0$.
Let $A_i=XP_i$ with each $P_i$ a flat polynomial of length $N-1$,
its first eight coefficients positive. Since all $A_i(1)$ are odd,
one possible flip of a final sign ensures
$\prod_i A_i(1)\equiv3\bmod4$. Take the matrix with rows
\[
       R_i=A_i(X^{d_i})e_i-e_{i+1},\quad e_{m+1}=e_1,\qquad
       F=\det R=\prod_i A_i(X^{d_i})-1 .
\]
In characteristic two
\[
       F=\Big(\sum_{j=1}^{N-1}X^j\Big)^{k_0}+1
         =(1+X)^{k_0(N-1)}.
\]
The degree is $k_0(N-1)$ and $F(1)\equiv2\bmod4$, so $F$ is
irreducible. Its modulus on the unit circle has order $N^{m/2}$.
At $1/3$ each factor has modulus at most $1/2$, and at $4/5$
each factor exceeds one. For the latter the geometric lower bound
$u(1-2u^8)/(1-u)>1$ holds for both $u=4/5$ and $u=16/25$.
Take an intermediate root $\lambda$ and set $a_1=1$,
$a_{i+1}=A_i(\lambda^{d_i})a_i$ cyclically. This is consistent
and gives precisely a one-dimensional kernel. In particular
$a_i\in\Q(\lambda)$ for all $i$.

Each row is a difference of two length-$2N$ words in the
simplex alphabet. Since the matrix is nonsingular over $\Q(X)$,
every nonzero lift misses a row. Using the two words of that
row as in \namedref{Theorem}{thm:two-scales} gives the lower bound in (i).
For the upper bound use $C_R\ll_m N^{(m-1)/2}$ by the minor
formula. Thus \namedref{Lemma}{lem:adj} gives scale at least $c_m'\sqrt N$
for the full point kernel. Apply \namedref{Lemma}{lem:affinity} with the
identity projection and then \eqref{eq:lrr}.

For (ii) take independent blocks of length $3N$ with the word
in each block equal to $X^jR_i$, where $i$ and $0\le j<N$ are
independent and uniform. These are words in the indicated signed
alphabet with zero point reading. A missed row gives $N$ distinct
lifted readings. For a string of full blocks, reveal all row
indices and all shifts except in blocks with that missed row.
The remaining shifts are distinguished jointly because the
coefficient of the nonzero lifted row is a sum of monomials
$X^{3Nl+j}$ with disjoint ranges of exponents for distinct
blocks $l$. Thus the average conditional entropy is at least
$(\log N)/m$ per block. Randomize the origin uniformly over the
$3N$ phases in a two-sided sequence. The resulting law is
stationary ergodic since the return map to each phase is an
independent block shift and the phases are permuted transitively.
For each interval condition also on the phase and the two partial
end blocks. The full blocks give the same lower bound, whereas
the point reading is determined by those boundary data. Their
cost is bounded independently of the interval length for fixed $N$.
This proves (ii).
\end{proof}

The last example uses correlations on the scale of the blocks.
Its entropy comparison is for finite compositions, with no
claim transferring the dimension of an independent model to an
arbitrary stationary source.

\section{One word equation versus two}\label{sec:whole}

Consider the four maps $x\mapsto\lambda x\pm1\pm\tau$ with equal
weights, as in \cite[Section~4, equation~(5)]{V25}. The parameter
domain here is $(0,1)\times\R$. We can equivalently observe
\[
 U(X)+YV(X),\qquad U,V\in\{0,1\}[X],
\]
where the notation means that the coefficients are binary.
At any given length the linear part, the change of scale by two
and the translation used to pass between the two readings are the
same for all words. Thus a nontrivial word equation has the form
\begin{equation}\label{eq:four-words}
 A(X)+YB(X)=0,\qquad A,B\in\{-1,0,1\}[X],\qquad (A,B)\ne(0,0).
\end{equation}
Every such pair is realized by two words of equal length.

For $k\ge1$ write $\mathcal Z_k$ for the family of common
solution sets of one to $k$ such equations. We use the whole
solution set in the parameter domain, including every vertical
line contributed by a common zero. This makes precise one reading
of the terminology following Definition~10 of \cite{V25}.
That paper also describes the solution set as a finite union
of curves. The distinction matters even for connected sets.

\begin{theorem}\label{thm:whole}
Put $a_\lambda=\min(\log4,\log(1/\lambda))$ in this section.
The following assertion holds exactly when $k\ge2$. For every
$\eps>0$ there are $\delta>0$ and $C<\infty$ such that if
$\eps<\lambda<1-\eps$, $M(\lambda)\ge C$ and
$h(\lambda,\tau)\le a_\lambda-\eps$, then some
$Z\in\mathcal Z_k$ through the point satisfies
$h(Z)\le a_\lambda-\delta$.

In fact, for $k=1$ there are a polynomial $Q\in\Z[X]$, an open
interval $J\subset(1/4,1/2)$ of positive length and an $\eps>0$
such that, for every transcendental $\lambda\in J$ and every
rational $\lambda\in J$ of reduced denominator greater than $10$,
\begin{equation}\label{eq:whole-counter}
 h(\lambda,Q(\lambda))\le a_\lambda-\eps,\qquad
 h(Z)\ge a_\lambda+\eps
 \quad((\lambda,Q(\lambda))\in Z\in\mathcal Z_1).
\end{equation}
\end{theorem}

\subsection{Two equations realize the graph partition}

Suppose a graph $G$ is contained in a nontrivial word equation.
Let $\mathcal{E}$ be the set of all word equations vanishing on
$G$. Assume that $G$ is defined over infinitely many first
coordinates. The determinant $AB'-A'B$ of any two rows from
$\mathcal{E}$ vanishes identically. Fix a first row $(A_0,B_0)$.
Outside the finite set $S$ of common roots of $A_0,B_0$ in $(0,1)$
the first equation implies all the others.

At each $x\in S$ the evaluated rows span a space of dimension at
most one. Whenever this dimension is one, choose a row nonzero at
$x$, giving a finite list $E_1,\ldots,E_l$. If the list is empty
we are done. Otherwise form the second equation
\[
                  E_*=\sum_{j=1}^l X^{(j-1)N}E_j.
\]
For large $N$ the words occupy disjoint blocks, so this is still
a word equation. At each of the selected $x$ the first nonzero
evaluated row dominates all the later ones for large $N$, since
$0<x<1$. Take one $N$ for the finite list. The two equations now
cut out exactly the common zero set of $\mathcal{E}$, which has
the same word partition as $G$ at \emph{every} length. This
combines with \namedref{Remark}{rem:four} to give the positive assertion, even
with $\delta=\eps/2$ and without the restriction of $\lambda$ to a
compact interval. Only concatenation and padding of differences of
words were needed in this reduction.

\subsection{A forced extra line}

Take
\[
       Q=1-X-X^2+2X^3-X^4+X^5+X^6-X^7,\qquad
       G=\{(x,Q(x)):0<x<1\},\qquad g=h(G).
\]
The coefficients of $A+QB$ have absolute value at most
$1+\|Q\|_1=10$. At the parameters in \eqref{eq:whole-counter},
transcendence or the rational root theorem implies that a word
equation through the point vanishes identically on $G$. In
particular the point entropy rate is $g$. Every such equation is
\begin{equation}\label{eq:BQ}
               B(X)(Y-Q(X))=0,\qquad B\ne0,
       \qquad B,QB\in\{-1,0,1\}[X].
\end{equation}

We claim that $B$ has a root in $(0,4/5)$. Divide out the initial
power of $X$ and adjust the sign to obtain $T=\sum_i t_iX^i$
with $t_0=1$. The two coefficient constraints still hold. Use
zeros for indices outside the polynomial. From each prefix
$(t_0,\ldots,t_{i-1})$ form its extensions by $t_i\in\{-1,0,1\}$
subject to
\[
 |t_i-t_{i-1}-t_{i-2}+2t_{i-3}-t_{i-4}+t_{i-5}+t_{i-6}-t_{i-7}|\le1 .
\]
There are $136$ surviving prefixes at length $21$, including any
extendible ones. On them
\begin{equation}\label{eq:enumeration}
 \max\left(4^{21}+\sum_{i=0}^{20}t_i4^i5^{20-i}\right)
              =-1264349011727 .
\end{equation}
Here is the complete integer computation, in Python.
\begin{quote}\begin{minipage}{\linewidth}\small
\begin{verbatim}
q = [1,-1,-1,2,-1,1,1,-1]
S = [(1,)]
for i in range(1,21):
    S = [t+(a,) for t in S for a in (-1,0,1)
         if abs(a+sum(q[j]*t[i-j] for j in range(1,min(i,7)+1))) <= 1]
assert len(S) == 136
assert max(4**21 + sum(t[i]*4**i*5**(20-i) for i in range(21))
           for t in S) == -1264349011727
\end{verbatim}
\end{minipage}\end{quote}
The term $4^{21}/5^{20}$ bounds the entire remaining tail at
$4/5$. Hence $T(4/5)<0<T(0)$. Let $\alpha\in(0,4/5)$ be a root.
The full solution set $Z$ contains $G$ and the line $X=\alpha$.
All extra vertical lines meet $G$.

\subsection{Uniform information recovered on the extra line}

Consider the polynomials
\[
 T_0=1-X^3-X^5-X^6-X^7,\qquad T_1=T_0+X^{12}+X^{13}+X^{17}.
\]
Both $T_j$ and $QT_j$ have coefficients in $\{-1,0,1\}$, by
multiplication. Since $T_1-T_0$ is positive on the positive axis,
choose $j$ with $T_j(\alpha)\ne0$. The pair $(-QT_j,T_j)$ gives
a substitution of two words of length $25$, padding with zeros.
It preserves the entire graph reading, but changes $V(\alpha)$
by $T_j(\alpha)$. Two values on the extra line determine
$V(\alpha)$.

Divide the random word into disjoint $25$-letter blocks and a
remainder. Reveal the remainder and the bits outside the support
of the prescribed pair of differences. In each block there are
$d_j$ bits in this support, where $d_0=18$ and $d_1=30$.
Reveal them all unless they form one of the two prescribed
patterns, in which case reveal just that fact. Each such marked
block retains one independent fair bit and has probability
$2^{1-d_j}$. The revealed data determine the graph reading.
Together with $V(\alpha)$ they determine the entire word. Indeed,
in the difference of two completions the first differing block
dominates the rest since $\alpha^{25}<1/2$. No lower bound on
$|T_j(\alpha)|$ is required. Thus
\[
 H_n(Z)-H_n(G)
 \ge \lfloor n/25\rfloor\,2^{-29}\log2.
\]
The same reveal shows that the graph itself loses at least this
amount of word information. Conditioning on $V$ leaves $U$
recoverable from the graph. With $\eta=2^{-29}(\log2)/25$ we have
\[
       \log2\le g\le\log4-\eta,\qquad h(Z)\ge g+\eta .
\]
In these bounds one may also use the simpler reveal which merges
just two complete $25$-letter words, replacing $\eta$ throughout
by $2\cdot 4^{-25}(\log2)/25$.

Take $\eps=\eta/4$ and
$J=(\exp(-g-2\eta/3),\exp(-g-\eta/3))$.
This gives \eqref{eq:whole-counter}. On this interval
$0<Q(\lambda)<1$ by direct estimation, so the four translations
are distinct. Rational numbers of arbitrarily large reduced
denominator in $J$ have arbitrarily large Mahler measure.
This proves \namedref{Theorem}{thm:whole}. In the example the two equations
$T_j(X)(Y-Q(X))=0$ already cut out $G$ exactly.

Notice that the extra line is far from the parameter point.
On a parameter domain restricted to $0<X\le1/2$, no nonzero
polynomial with coefficients in $\{-1,0,1\}$ has a zero, by the
finite geometric sum. The example concerns entropy on the full
solution set in the original domain.

\clearpage
\section*{Scope of the machine verification}
\pdfbookmark[1]{Scope of the machine verification}{formal}
\noindent\href{https://github.com/AxelHu/lean-formalizations/tree/b90d5e0b808c8de3583f5b9d90cdb86a5e84c45f/mahler-curves}{Lean sources, theorem guide and verification instructions}
\quad$\cdot$\quad
\href{https://github.com/AxelHu/lean-formalizations/blob/b90d5e0b808c8de3583f5b9d90cdb86a5e84c45f/mahler-curves/check.py}{Integer certificate}
\par\smallskip

The Lean 4 library \texttt{MahlerCurves} addresses
the three-map upper bound. It works directly with restrictions of
word readings as functions. In the graph case a second representative
of the rational function with nonvanishing denominator realizes each
point of regularity. Using squared Gram volumes, it compares any two
minimizers at different strict thresholds. Both
embed, after arbitrary degree shifts, into the real span of an
optimizer at a larger strict threshold. This yields a single choice
of curve before any law, word length or threshold is specified.

The selection and the exact conclusion for $2n<M$, including all
lengths in the transcendental case, require no lattice estimate.
The quantitative statements \texttt{single\_curve} and
\texttt{question\_1\_5} take one explicit input
\texttt{LatticeInput}, the finite-sum consequence of
\eqref{eq:lrr} at $s^2=4\pi/b$ on the lattice divided by $\sqrt b$.
The proof includes the primitive integral polynomial, the Gaussian
decoder, the one-letter moment estimate, arbitrary finite extra
records, and convergence of the entropy rates. The general lift in
more columns, the sharpness examples and the fixed-field estimates
are proved on paper.

The library \texttt{WordComponents} treats the four
maps via independent pairs of bits. Its theorem
\texttt{not\_whole\_dichotomy} has no lattice input. It constructs
rational examples of arbitrarily large Mahler measure using the
actual entropy limits. The proof checks the sign certificate
by kernel reduction and uses the complete-word value
$\eta=2\cdot 4^{-25}(\log2)/25$. The equality of all partitions
in \texttt{two\_partitions} is also unconditional.
With \texttt{LatticeInput}, the theorem \texttt{two\_dichotomy}
proves the positive assertion for $k=2$. Its finite bound
\texttt{two\_with\_error} uses $G(M)$ from \eqref{eq:main},
weakening the two-bit moment bound to the same variance
parameter as in the three-map proof. The sharper constant in
\namedref{Remark}{rem:four} is used only on paper.

\pdfbookmark[1]{References}{bibliography}

\end{document}